\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.00in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,graphicx}
\usepackage{microtype}
\usepackage[colorlinks=true]{hyperref}
\definecolor{linkblue}{RGB}{20,60,130}
\hypersetup{linkcolor=linkblue,urlcolor=linkblue,citecolor=linkblue,
pdftitle={Faster Witness Encryption and Null-iO from LWE},
pdfauthor={Sunghyeon Jo},
pdfsubject={Witness encryption and obfuscation for null circuits}}
\usepackage{url}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}

\newcommand{\pp}{\operatorname{poly}}

\newcommand{\eps}{\varepsilon}

\newcommand{\mhead}[1]{\paragraph{#1.}}
\newcommand{\paperlink}[2]{\href{#1}{#2}}

\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}
\newcommand{\bits}{\operatorname{bits}}
\newcommand{\bd}{\mathcal D}
\newcommand{\Eval}{\mathsf{EvalPK}}
\newcommand{\Fin}{\mathsf{FinishKey}}
\newcommand{\Sel}{\mathsf{Select}}
\newcommand{\Off}{\mathsf{Offers}}
\newcommand{\Bind}{\mathsf{Bind}}
\newcommand{\ct}{\mathsf{ct}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\cL}{\mathcal L}
\newcommand{\egc}{\varepsilon_{\rm gc}}
\newcommand{\eoff}{\varepsilon_{\rm off}}
\newcommand{\eA}{\varepsilon_{\rm A}}
\newcommand{\elwe}{\varepsilon_{\rm lwe}}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\mx}[1]{\lVert #1\rVert_{\max}}
\newcommand{\unif}{\mathrel{\gets}}
\newcommand{\eprint}[1]{\paperlink{https://eprint.iacr.org/#1}{ePrint #1}}
\newcommand{\bal}{2^{\ceil{m/3}}}

\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\title{Faster Witness Encryption and Null-iO from LWE}
\author{Sunghyeon Jo\\[0.25em]
  {\normalsize QED, Georgia Tech}}
\date{December 20, 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct witness encryption for NP with encryption time, ciphertext length and decryption time
$\bal\pp(\lambda,|C|,m)$, where $C$ verifies an $m$-bit witness. We also construct
null-iO with the same obfuscation time and output size for circuits on $m$ inputs.
Both constructions have perfect correctness. We assume subexponential security of decisional LWE
on uniform matrices with a subexponential modulus-to-noise ratio.

Brakerski, Jain, Komargodski, Passel\`egue and Wichs (SCN 2018) achieved exponent $1/2$.
Their variant with ciphertext exponent $1/3$ required encryption exponent $2/3$.
We separate public policy evaluation from private key sampling. One public computation
serves all rows of a witness partition. Conditional disclosure supplies the input labels of
a small garbled sampler for the row chosen by the recipient.

For every fixed integer $r\ge1$ we obtain encryption and length exponent $1/(r+2)$
with decryption exponent $r/(r+2)$. A growing number of blocks gives subexponential
encoding with a slower decoder. Under polynomial-time LWE security we achieve
balanced exponent $1/3+\eta$ for every fixed $\eta>0$.
\end{abstract}

\section{Introduction}\label{sec:intro}

How much of a witness search can an encryptor leave to the recipient?
Witness encryption~\cite{ggsw} lets a sender encrypt a bit under a Boolean circuit $C$.
Any accepting input recovers the bit. If $C$ never accepts, the ciphertext hides it.
An encryptor with time to try every input can simply decide which of these cases holds.
The question is whether a cryptographic assumption can save an exponential factor in this work.

Brakerski, Jain, Komargodski, Passel\`egue and Wichs~\cite{bjkpw} (BJKPW)
split the $m$ witness bits in half. They generate one attribute-based encryption (ABE) key for
each first half and one ciphertext for each second half. This gives encryption exponent $1/2$
from subexponentially secure learning with errors (LWE). They obtained the same exponent
for obfuscation of null circuits. They explicitly left improving on $1/2$ open,
writing \lq\lq Currently even achieving a compression factor of $1/3$ would
be significant progress\rq\rq{}~\cite[p.~2]{bjkpw}.

\subsection{Results}

We achieve this factor for both primitives. Write $p=2+\lambda+|C|+m$, with $\lambda$ the
security parameter. Our main assumption is decisional LWE with independent uniform public
columns, Gaussian width $n$, modulus $q=2^{n^{1/4}}$, and gap at most $2^{-n^\delta}$
against size $2^{n^\delta}$ for some constant $\delta>0$.
Section~\ref{sec:lwe} specifies the dimension family and quantifiers.
The reductions use neither circular security nor evasive LWE.

\begin{table}[t]
\centering
\caption{Standard-model bounds for $m$ witness or input bits. Each entry $c$ denotes
$2^{cm}$ up to polynomial factors in $p$ and rounding. Thus $0$ means polynomial time.
The last two columns give null-iO compiler time and circuit size.}\label{tab:costs}
\small
\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccccc@{}}
\toprule
& & \multicolumn{3}{c}{Witness encryption} & \multicolumn{2}{c}{Null-iO}\\
\cmidrule(lr){3-5}\cmidrule(l){6-7}
Construction & LWE & Encrypt & Length & RAM decrypt & Time & Size\\
\midrule
BJKPW, two blocks & Subexp. & $1/2$ & $1/2$ & $0$ & $1/2$ & $1/2$\\
BJKPW, three blocks & Subexp. & $2/3$ & $1/3$ & $1/3$ & $2/3$ & $1/3$\\
This work, balanced & Subexp. & $1/3$ & $1/3$ & $1/3$ & $1/3$ & $1/3$\\
This work, fixed $r$ & Subexp. & $1/(r+2)$ & $1/(r+2)$ & $r/(r+2)$ & --- & ---\\
This work, \S\ref{sec:poly} & Poly. & $\gamma$ & $\gamma$ & $\gamma$ & $\gamma$ & $\gamma$\\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}\footnotesize
The first two rows report \cite[Thms.~3.2 and 3.4, Cors.~3.3 and 3.5, \S3.4]{bjkpw}
under their subexponential LWE hypothesis. Rows three and four use Assumption~1
of \S\ref{sec:lwe}. The last row uses polynomial security at the same large modulus,
with $\gamma=1/3+\eta$ for fixed $\eta>0$. Dashes indicate a WE-only result.
\end{minipage}
\end{table}

Table~\ref{tab:costs} separates the costs that change. The two-block construction
allows polynomial-time random-access decryption, since a witness identifies two short records.
Our decoder still has to evaluate a policy of exponential size. BJKPW's
three-block construction already attains our balanced ciphertext and decryption bounds.
We reduce its encryption work by a factor of $2^{m/3}$ up to polynomial factors.
A sequential scan adds at most the ciphertext length in each construction.

Theorem~\ref{thm:we} gives the balanced encryption scheme. Theorem~\ref{thm:null}
uses its explicit decoder to preserve the exponent in null-iO. Theorem~\ref{thm:trade}
permits arbitrarily small fixed encryption exponents. When $m/\log p\to\infty$,
one uniform encoder takes $2^{O(m^{2/3}(\log p)^{1/3})}$ time, with decoding potentially
superpolynomial in the ciphertext length. Theorem~\ref{thm:weak} trades a small
increase in the exponent for polynomial-time LWE security and, for bounded-depth
verifiers, a quasipolynomial modulus.

\subsection{Technical overview}\label{sec:overview}

\mhead{Where the extra exponent comes from}
Write a witness as $(a,v,z)$ of lengths $m_1,m_2,m_3$. Following
\cite[Thm.~3.4]{bjkpw}, put a disjunction over the last block inside the ABE policy.
We use the convention that a zero policy value grants access. Thus the row indexed by
$a$ has policy
\begin{equation}\label{eq:policy}
 f_a(v)=\neg\bigvee_{z\in\{0,1\}^{m_3}} C(a,v,z).
\end{equation}
The functional key can be short even when the policy has $2^{m_3}$ leaves.
Generating all $2^{m_1}$ keys separately still visits $2^{m_1+m_3}$ leaves.
Thus BJKPW spend $2^{\max(m_1+m_3,m_2)}\pp(p)$ time to write
$2^{\max(m_1,m_2)}\pp(p)$ bits. We reduce the time to
$2^{\max(m_1,m_2,m_3)}\pp(p)$, matching their sequential decryption bound.

\mhead{One public computation}
In the ABE of Boneh et al.~\cite{bgg}, key generation first computes a public matrix
$D_a=\Eval(B,f_a)$ from input matrices $B$. Only the final preimage sampler
needs the trapdoor. Build a single Boolean circuit
\begin{equation}\label{eq:public}
 U_B(a)=\bits(D_a)
\end{equation}
by making the row address an input to the public computation.
It has $2^{m_3}\pp(p)$ gates, polynomial depth and polynomial output length.
The encryptor evaluates the public matrix rule a second time, now on the gates of
$U_B$ with fresh matrices on the address bits. This produces one matrix per output bit,
common to every address. In particular, the encryptor has not evaluated $U_B$ at
any particular address.

\mhead{Delivering a key}
Garble a separate small sampler for each row, with its trapdoor and coins as inputs.
For each bit of $D_a$ the recipient needs one of two input labels. Simply publishing
both labels would allow other inputs to the sampler. Instead, conditional disclosure
under the second set of matrices delivers the label selected by $U_B(a)$.
Each row costs polynomial time given the common matrices. The recipient opens one row
by traversing $U_B$, then uses the resulting key on the ciphertext indexed by $v$.
Only the short private part of key generation is garbled. This step needs no
homomorphic encryption of secret data.

\mhead{Why simulation works}
On a false statement every row rejects every attribute. We would like to apply ABE
security, but its experiment gives a list of keys and no trapdoor.
First simulate the disclosures for the unselected labels. Now the rest of the
ciphertext uses each garbling on a single input, so we can simulate the garbling
and the selected labels from its output key. Only at this point can the reduction
construct the whole view from the ABE experiment. It may spend $2^{m_1+m_3}\pp(p)$
time computing all public digests. The gap between this budget and honest encryption
time is essential to the argument.

\mhead{Two uses of the structure}
For null-iO we evaluate a fixed decoder on encrypted data and compare a short
encrypted output with a hidden target. There are only two possible plaintext outcomes.
We impose separate terminal equations for them, obtaining correctness on every input
simultaneously. For faster encryption we instead cut the public tree into subtrees.
The subtree address is again a short input to a common circuit. A single recursive
encoding supplies labels for the digest of that circuit, while the list of packets
stays in an explicit garbling at the current level.

\subsection{Related work}

Our gate operations and the short-key mechanism specialize \cite[\S4]{bgg}.
We use the selective simulation approach and conditional disclosure of
Quach, Wee and Wichs~\cite[Def.~3.1 and \S\S4.1, 4.2.1, 4.4]{qww}.
Their compiler can protect a private computation by homomorphic evaluation followed by
garbled decryption. Here the long computation is public, so its outputs can select
labels directly. Bitansky and Garg~\cite[\S\S1.2, 3 and Construction~3.3]{bg}
alternate laconic evaluation and garbling for repeated sequential computation.
Our recursion acts on parallel subtrees. Local substitution of gate circuits
proves the closure property it needs. The null compiler adapts the permutation
programs and encrypted evaluation of Wichs and Zirdelis~\cite[\S\S4--5 and Thm.~6.4]{wz}.

\begin{table}[tb]
\centering
\caption{Witness encryption in different models. The first two rows count classical
oracle queries. Their size variable $n$ is defined separately in each work.}\label{tab:models}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Scheme & Model & Honest time & Security budget\\
\midrule
Hair--Sahai~\cite[Thm.~1.1]{hs} & Prime-order generic group & $\pp(n)$ & $n^{(\log n)^c}$\\
Guan--Yogev~\cite[Thm.~4.1]{gy} & Random oracle & $O(T)$ & $\lfloor T^{2-\eps}\rfloor$\\
Theorem~\ref{thm:we} & Standard, decisional LWE & $\bal\pp(p)$ & $2^{p^2}$ gates\\
\bottomrule
\end{tabular*}
\end{table}

Table~\ref{tab:models} places the result alongside two 2026 constructions.
Hair and Sahai take $n=\max\{2,\lambda,|\varphi|\}$ and any fixed $c>0$.
Their advantage bound is the reciprocal of the query budget and their correctness error
is at most $2^{-n}$. For Guan and Yogev, $n$ counts the circuit description and unary
security parameter, $0<\eps<1$ is fixed, and $n\le T\le n^{O_\eps(1)}$ counts word
operations. They give negligible advantage even with unbounded local computation,
correctness error $2^{-\Omega_\eps((\log n)^2)}$, and extraction for polynomial-time
adversaries within the query bound. We study false-statement hiding in the standard model.

\section{Preliminaries}\label{sec:pre}

All logarithms are binary and $[j]=\{1,\ldots,j\}$. We measure time in bit operations, including polynomial cost
in address lengths for indexing. A traversal of a regular circuit can also use level order
with sorting of wire records at polylogarithmic overhead. We count the generation of all
circuits, tables, public data and random bits. We write $\mx{X}$ for the maximum
absolute entry of an integer array and use centered residues in $[-q/2,q/2)$ when
taking this norm modulo $q$. Write $\mathsf{Round}_q$ for the bit identifying the nearer
of $0,q/2$ on the circle, returning one on $[q/4,3q/4)$ in canonical representatives.
Intervals of integers are half open unless both endpoints are bracketed.

\subsection{Witness encryption and null-iO}

Fix the statement in a verifier to obtain a Boolean circuit $C$ on $m$ witness bits.
A polynomial-time relation can be compiled once without introducing witness bits.
Use bounded fan-in NAND, NOT and public literals, with a fixed order on operands.
Here $|C|$ charges the description in this representation. Ignored padding positions
are appended at the end, and the canonical map on witnesses fills them with zeros.
For $m=0$ we can evaluate $C$ directly, returning the message on acceptance and zero
otherwise, or the constant output circuit for obfuscation.

\mhead{Witness encryption}
For every bit $\mu$, every $w$ with $C(w)=1$ and every encryption tape, we require
$\mathsf{Dec}(\mathsf{Enc}(1^\lambda,C,\mu),w)=\mu$. For $C\equiv0$ we bound the
distinguishing gap between the two message distributions. The circuit may appear in
the clear. Following \cite[Defs.~2.4 and 3.1]{bjkpw}, the compression factor of XWE
measures encryption time. We give separate bounds on length and witness decryption.
Malformed encodings and nonwitnesses yield $\bot$.

\mhead{Null indistinguishability obfuscation}
For \emph{every} circuit $C$ and every compiler tape, the output circuit of
$\mathcal O(1^\lambda,C)$ must agree with $C$ on all $2^m$ inputs. We compare
descriptions of compiled circuits for any two identically zero circuits of equal size
and input length~\cite[Def.~3.6]{bjkpw}. We measure XniO compiler time with a
$\pp(p)$ factor. The printed Definition~3.7 of~\cite{bjkpw} uses $\pp(|C|)$
for arbitrary $\lambda$. The bounds coincide when $\lambda,m\le\pp(|C|)$.

\mhead{Security convention}
Gap means absolute difference in acceptance probabilities of a one-bit test.
We allow nonuniform classical circuits, or quantum circuits with classical inputs under
the corresponding quantum assumption. Instances, indices and classical advice may be
fixed independently of fresh coins. We charge advice, preprocessing and the final test
to circuit size. All reductions generate classical data and invoke the test once.
We write $(s,\epsilon)$-security for gap at most $\epsilon$
for all tests of size at most $s$.

\subsection{Decisional LWE and finite coins}\label{sec:lwe}

For a dimension $n$, a modulus $q=2^L$ and a sample count $j$, let $\cL(n,L,j)$
denote the comparison
\begin{equation}\label{eq:lwe}
 (U,s^\top U+e^\top)\quad\text{versus}\quad(U,z^\top)
 \qquad\text{over }\Z_q .
\end{equation}
Here $U\in\Z_q^{n\times j}$, $s\in\Z_q^n$ and $z\in\Z_q^j$ are independent
uniform arrays. The entries of $e$ are independent of these and of each other,
with law $\chi=D_{\Z,n}$ of mass proportional to $\exp(-\pi x^2/n^2)$ at $x\in\Z$.

\mhead{Assumption 1 (subexponential LWE)}\label{ass:lwe}
There is a fixed $\delta>0$ such that for every fixed polynomial $P$ there is
$n_0(P)$ for which, whenever $n=L^4\ge n_0(P)$ with $L$ a power of two,
every $j\le P(n)$ and every test of size at most $2^{n^\delta}$ give gap
at most $2^{-n^\delta}$ in~\eqref{eq:lwe}. We may decrease $\delta$ to a positive
rational. The modulus-to-width ratio is $2^{n^{1/4}}/n$. The ratio to the support
bound used below is $2^{n^{1/4}}/n^2$.

\mhead{Parameters}
Use statistical slack $h_0=p^4$. At a layer with public depth bound $d$, set
\begin{equation}\label{eq:scale}
 b_0=\ceil{\max\{4,1/(4\delta)\}},\quad x=h_0+d+256,\quad
 L=2^{\ceil{\log(x^{b_0})}},\quad n=L^4,\quad B_e=n^2,\quad g=nL .
\end{equation}
The dimensions are local to each layer. We choose them in the order in which circuits
are built and sample fresh independent coins at distinct layers.
Since $x^{b_0}\le L<2x^{b_0}$, we have $n^\delta\ge x$ and
\begin{equation}\label{eq:slack}
 (d+1)\big(h_0+\log((n+1)L+2)\big)=o(L).
\end{equation}
Indeed $\log(g+1)\le1+5\log L$ and $(d+1)h_0\le x^2$.
We use $\elwe$ with a layer subscript when needed for the single gap in~\eqref{eq:lwe}
at the relevant reduction size.

Use a bounded law $\widehat\chi$ on $[-B_e,B_e]$. Truncate and normalize $\chi$,
approximate the cumulative probabilities, round monotonically on a grid of mesh
$2^{-L/8}$ and make the last endpoint one. Use $L/8$ fair bits to index this table.
A geometric majorant beyond $B_e$ and the sum of endpoint errors give
\begin{equation}\label{eq:finite}
 \TV(\chi,\widehat\chi)
 \le O(e^{-\pi n^2})+O((2B_e+1)2^{-L/8})<2^{-3h_0}
\end{equation}
for sufficiently large parameters. Range reduction and the exponential series with
$O(\log(B_e+2))$ guard bits beyond the target precision suffice for the table,
using interval arithmetic and running maxima on lower approximations. Its construction
and a padded lookup have polynomial bit cost in $n,L$. We use exact uniform samples
for ring elements and for intervals of power-of-two length.

\subsection{Public gate evaluation}\label{sec:gates}

Let $G_n=I_n\otimes(1,2,\ldots,2^{L-1})$, abbreviated $G$, and write $\bd(Y)$
for columnwise little-endian binary decomposition of canonical residues.
Then $G\bd(Y)=Y$. For a wire of value $x$ with public matrix $P_x\in\Z_q^{n\times g}$,
we transport rows $c_x$ and, in proofs, integer matrices $S_x$ satisfying
\[
 c_x=s^\top(P_x-xG)+e_x^\top,\qquad P_x-xG=AS_x .
\]
Either relation may be used alone. For literal $x$ use $(xG,0,0)$.
Negation maps $(P,c,S)$ to $(G-P,-c,-S)$. For $z=1-xy$ put
\begin{equation}\label{eq:nand}
 P_z=G-P_x\bd(P_y),\qquad
 c_z=-c_x\bd(P_y)-x c_y,\qquad
 S_z=-S_x\bd(P_y)-x S_y .
\end{equation}
Only the last two operations need the bit $x$. We denote the first computation on
input matrices $B$ for a circuit $f$ by $\Eval(B,f)$. It depends on the ordered
circuit, including the implementation of each negation. We never fold constants.

\begin{lemma}[Gate bounds]\label{lem:gates}
At depth $d$ the maximum entry of either error or relation is at most
$H=(g+1)^d$ times its input bound. Replacing each gate by the public bit computation
costs $\pp(g)$ per gate and multiplies depth, counting an input layer, by
$O(\log^2(g+2))$.
\end{lemma}
\begin{proof}
The identity
\[
 P_x\bd(P_y)-xyG=(P_x-xG)\bd(P_y)+x(P_y-yG)
\]
proves both recurrences, as in~\cite[\S4]{bgg}. In integer lifts each new entry
sums at most $g+1$ signed old entries. Repeated inputs and fan-out do not affect
this path bound.

Decomposition is wiring. For each output entry sum at most $g$ masked $L$-bit
words modulo $2^L$ in a balanced tree, then subtract from a constant.
A carry map $c\mapsto a\lor(b\land c)$ composes by
$(a,b)\circ(u,v)=(a\lor(b\land u),b\land v)$. A balanced tree for each
prefix gives depth $O(\log(L+2))$ per addition, even with separate trees.
This proves the claim with unrestricted public fan-out.
\end{proof}

\subsection{Hashing with a leaked residue}

\begin{lemma}\label{lem:hash}
Let $X$ be uniform in $\Z_q^{n\times u}$, let $r$ be an independent uniform
binary $u$-column, and let $Y$ be an independent uniform column of height $n$.
For fixed $e$ the distance between $(X,Xr,e^\top r)$ and $(X,Y,e^\top r)$,
with the leakage taken modulo $q$, is at most $\tfrac12\sqrt{q^{n+1}/2^u}$.
Without leakage the bound is $\tfrac12\sqrt{q^n/2^u}$.
For independent columns sharing $X,e$, multiply by the number of columns.
\end{lemma}
\begin{proof}
Distinct binary strings differ by a unit in some coordinate, even over $\Z_{2^L}$.
Conditioning on all other matrix columns gives collision probability $1/Q$,
where $Q=q^n$. On a nonempty fiber of $e^\top r=a$ of size $M_a$, write
$p_{X,a}$ for the conditional law of $Xr$. Counting equal and unequal pairs gives
\[
 \E_X\sum_y p_{X,a}(y)^2=\frac1{M_a}+\frac{1-1/M_a}{Q},
 \qquad
 \E_X\sum_y(p_{X,a}(y)-1/Q)^2=\frac{1-1/Q}{M_a}.
\]
Cauchy--Schwarz and Jensen bound the average distance by
$\sqrt{Q-1}\sum_a\sqrt{M_a}/(2\cdot2^u)$. Apply Cauchy--Schwarz to the
at most $q$ fibers, or to one fiber without leakage. The estimate averages over
$X$. For the column hybrid, generate every other column given $X,e$.
\end{proof}

\subsection{Bounded coset sampling}\label{sec:gpv}

We need two ways to sample the same key. Their distributions must be close over a
long list, while even a failed sampling trial must leave a usable key.
We give a finite version of the Gaussian preimage sampler of~\cite{gpv}.

\begin{lemma}[Two descriptions of a coset]\label{lem:sample}
Let $J=[X\mid G-XR_0]$ where $X$ has $u$ columns, $R_0$ is integral,
$\mx{R_0}\le H$ with $H\ge1$, and $t_0=u+g\ge2$. Allow a known column permutation.
For a target $\tau\in\Z_q^n$ put
\[
 D_0=t_0^3H,\qquad \sigma=8h_0D_0,\qquad K_0=t_0(h_0+1)\sigma .
\]
A fixed-tape-length algorithm outputs an integer $k$ with $Jk=\tau\bmod q$
and $\mx{k}\le K_0$ on every tape. Its cost is polynomial in
$t_0,\log(H+1),h_0$. In the parameter ranges below its law is within
$\eps_s=t_0 2^{-2h_0}$ of the law proportional to
$\exp(-\pi\|k\|_2^2/\sigma^2)$ on the coset for all sufficiently large parameters.
This ideal law depends only on $J,\tau,\sigma$.
\end{lemma}

\begin{proof}
Work first in the displayed column order. A preimage is
$v_0=(R_0\bd(\tau),\bd(\tau))$, written in blocks. For the modular kernel of $G$
use $2e_i-e_{i+1}$ for $i<L$ and $2e_L$ in each digit block, where $e_i$ are unit
vectors. These generators have determinant of absolute value $2^L$ per block.
Surjectivity of $G$ gives index $q^n$, proving that they form a basis.
A basis of the integer kernel of $J$ modulo $q$ consists of
\[
 (R_0 b,b)\quad\text{for each gadget basis vector }b,\qquad
 (e_i-R_0\bd(X_i),-\bd(X_i))\quad(1\le i\le u),
\]
where $X_i$ is column $i$. Both families lie in the kernel.
The map $(x,y)\mapsto x-R_0y$ sends the first family to zero and the second
to the unit vectors. Subtracting the corresponding combination of the second
family leaves $(R_0y',y')$ with $Gy'=0$. This proves generation and independence
for arbitrary $X$. The entries in the two families are bounded respectively by
$\max(3H,2)$ and $1+gH$, so all Euclidean lengths are at most $D_0$.

Write $b_i^*$ for the Gram--Schmidt vectors of the ordered basis $b_i$.
Start at $v_0$ and process $i=t_0,\ldots,1$. At each step put
\[
 \alpha_i=-\frac{\langle v,b_i^*\rangle}{\|b_i^*\|_2^2},\qquad
 r_i=\frac{\sigma}{\|b_i^*\|_2}\ge 8h_0,\qquad
 v\gets v+z_i b_i .
\]
First consider sampling $z_i$ on $\Z$ with weight
$\exp(-\pi(z_i-\alpha_i)^2/r_i^2)$. Each point has a unique coefficient sequence.
Step $i$ fixes its final orthogonal component of length
$|z_i-\alpha_i|\|b_i^*\|_2$. Thus the numerators multiply to the desired weight.
The Fourier series of the periodized Gaussian gives
\[
 \sum_{z\in\Z} e^{-\pi(z-\alpha)^2/r^2}
 =r\left(1+2\sum_{j\ge1}e^{-\pi r^2j^2}\cos(2\pi j\alpha)\right).
\]
The relative error from $r_i$ is at most $\xi=4e^{-\pi(8h_0)^2}$.
The largest and smallest products of normalizers have ratio at most
$((1+\xi)/(1-\xi))^{t_0}$. Renormalization costs $O(t_0\xi)$ in variation
since $t_0\xi=o(1)$ here.

Restrict to $|z_i-\alpha_i|\le(h_0+1)r_i$. Comparing the two tails with
integrals starting at $h_0$ in scaled units and dividing by $r_i(1-\xi)$
loses $O(e^{-\pi h_0^2})$ uniformly in the center. Make $1024h_0^2$ independent
trials and keep the first success. Propose an integer from the smallest
power-of-two range covering the interval's integers, rejecting points outside.
Accept inside with the indicated weight rounded to a dyadic probability in $[0,1]$
within $2^{-6h_0}$. The proposal range has length at most $4(h_0+1)r_i+2$.
At least $r_i/2$ central integers have weight at least $e^{-\pi/4}$.
Thus success per trial exceeds $1/(40h_0)$ eventually. The failure probability
is at most $e^{-25.6h_0}$ and coupling rounded decisions costs at most
$1024h_0^2 2^{-6h_0}$ per step. On failure choose a nearest integer to $\alpha_i$.
All choices lie in the interval, and all updates preserve the coset. Hence
$\|v\|_2\le\sqrt{t_0}(h_0+1)\sigma\le K_0$. Summing the errors gives $\eps_s$.

Gram determinants are positive integers with bit length $O(t_0\log(t_0D_0))$
by Hadamard's inequality. Determinant ratios bound the bit lengths of the squared
orthogonal lengths, and rational projection coefficients obey the same polynomial
bound by minors. The center is linear in $v$, so each update adds at most a polynomial
to its bit length. Compare endpoints by squaring rational quantities on each side
of the center. Approximating exponentials on $[0,\pi(h_0+1)^2]$ takes polynomial
precision and time. Pad trials and tape positions to these public bounds.
Undo the permutation and encode the key in fixed-width signed coordinates.
For statistical comparisons map out-of-range ideal keys and empty cosets to a
common dummy. This postprocessing cannot increase distance.
\end{proof}

\section{Many-Key ABE and Public-Digest Label Delivery}\label{sec:blocks}

We give the reductions for a fixed list of policies and a fixed list of public
addresses. A list can be exponentially long. In each reduction the list length
enters the time and the loss, while the LWE sample count stays polynomial in
the local dimension. This distinction matters because \cite[Def.~2.1]{bjkpw}
quantifies over polynomial lists. We use single-input ABE throughout.

\subsection{Short keys for a list of policies}\label{sec:abe}

For $\ell$ attribute bits and policy depth $d$, take the parameters
of~\eqref{eq:scale} and set
\[
 w_0=(n+1)L+8h_0,\qquad w_*=w_0+g,\qquad t_0=w_*+g .
\]
Use $H$ from Lemma~\ref{lem:gates} in Lemma~\ref{lem:sample}.

\mhead{Setup}
Take independent uniform $X\in\Z_q^{n\times w_0}$ and $R_A\in\{0,1\}^{w_0\times g}$.
Set $A=[X\mid G-XR_A]$. Draw independent uniform matrices
$B_i\in\Z_q^{n\times g}$ for $i\in[\ell]$ and $\tau\in\Z_q^n$.
Publish $P=(A,B,\tau)$ with $B=(B_i)_i$ and keep $R_A$.

\mhead{Key generation}
Compute $D_f=\Eval(B,f)$. The circuit $\Fin(P,R_A,D_f,\rho)$ uses tape $\rho$
to return just one key column satisfying
\begin{equation}\label{eq:key}
 [A\mid D_f]k_f=\tau\bmod q,\qquad \mx{k_f}\le K_0 .
\end{equation}
Apply Lemma~\ref{lem:sample} in order $[X\mid D_f\mid G-XR_A]$
with first block $[X\mid D_f]$ and $R_0=[R_A^\top\mid 0]^\top$,
then restore the order in~\eqref{eq:key}. The sampler size is independent of $|f|$.

\mhead{Attribute encryption}
For $v\in\{0,1\}^\ell$ and bit $\mu$ sample a uniform $s\in\Z_q^n$,
$e\unif\widehat\chi^{w_*}$, $e'\unif\widehat\chi$ and fresh uniform binary
$S_i\in\{0,1\}^{w_*\times g}$ independently. Send $v$ and
\begin{equation}\label{eq:ae}
 c_0=s^\top A+e^\top,\qquad
 c_i=s^\top(B_i-v_iG)+e^\top S_i,\qquad
 \beta=s^\top\tau+e'+\mu q/2 .
\end{equation}
The $S_i$ are private coins of this encryption.

\mhead{Attribute decryption}
Evaluate $f$ and its row $c_f$. If $f(v)=1$, return $\bot$.
Otherwise return $\mathsf{Round}_q(\beta-[c_0\mid c_f]k_f)$.
Equation~\eqref{eq:key} cancels the secret term, and $\mx{e^\top S_i}\le w_*B_e$.
On every tape the error is bounded by
\begin{equation}\label{eq:ea}
 E_A=B_e+t_0K_0w_*B_eH
     =B_e+8h_0(h_0+1)t_0^5w_*B_eH^2<q/4 .
\end{equation}
One factor of $H$ comes from the key bound and the other from the evaluated row.
Since $t_0=O(nL)$, the logarithm is at most
$2d\log(g+1)+O(\log(nL)+\log h_0)$, so~\eqref{eq:slack} suffices.

\begin{lemma}[Selective list security]\label{lem:abe}
Fix $J$ policies and $I$ attributes before setup, with $f(v)=1$ for every
cross-pair. Given $P$, all independently generated keys and the $I$ independently
randomized attribute ciphertexts, the gap between common messages zero and one is
at most $I\eA(J)$, where
\begin{equation}\label{eq:aloss}
 \eA(J)=2\left[2J\eps_s+(1+\ell)g2^{-4h_0}
              +(w_*+1)2^{-3h_0}+\elwe\right].
\end{equation}
Each decision challenge has $w_*+1$ columns.
\end{lemma}

\begin{proof}
Change the attributes in order. In a switch at $v^\star$, generate every other
ciphertext publicly under the current $P$, with fresh coins, message one before
the selected position and zero after it. We give the path from either selected
message to the same distribution.

\begin{enumerate}
\item Conditional on setup, replace all keys by independent ideal coset samples.
Lemma~\ref{lem:sample} costs $J\eps_s$. The ideal keys depend only on the public
matrices and target. Replace $A$ by uniform at cost at most
$(g/2)\sqrt{q^n/2^{w_0}}\le g2^{-4h_0}$ by Lemma~\ref{lem:hash}.
The remaining experiment is common randomized processing.
\item Use the selected ciphertext's own $S_i$ to set $B_i=AS_i+v_i^\star G$.
Condition on $e$, independent of $A$. Lemma~\ref{lem:hash} replaces uniform
matrices by $AS_i$ even given the residues $e^\top S_i$, at cost at most
$(\ell g/2)\sqrt{q^{n+1}/2^{w_*}}\le\ell g2^{-4h_0}$.
These residues suffice to compute the old rows. The new rows are $c_i=c_0 S_i$.
\item Evaluate the relation matrices in~\eqref{eq:nand} at $v^\star$.
Each rejecting policy satisfies $D_f=AS_f+G$ with $\mx{S_f}\le H$.
Use Lemma~\ref{lem:sample} with first block $A$ and $R_0=-S_f$.
This costs another $J\eps_s$ and gives efficient samplers even for a rank-deficient
$A$. The two bases need only describe the same coset.
\item Receive a uniform challenge matrix $[A\mid\tau]$ and answer $(c_0,\gamma)$.
Sample the $S_i$, generate the programmed matrices and all keys as above, and use
$c_i=c_0S_i$ and $\beta=\gamma+\mu q/2$. For an LWE answer the finite-law
cost is $(w_*+1)2^{-3h_0}$ by~\eqref{eq:finite}. Replacing the answer costs
$\elwe$. The last coordinate is now uniform independent of the rest, even though
the derived rows can be correlated.
\end{enumerate}

Reverse for the other message. These are real-to-real switches with a fresh
programming for each selected index. Summing them proves~\eqref{eq:aloss}.
\end{proof}

\subsection{Conditional disclosure for public outputs}\label{sec:offers}

Let $F$ be a public Boolean circuit on $b$ address bits with $s_F$ outputs.
Sample a public string $R=(P_1,\ldots,P_b)$ of independent uniform $n\times g$
matrices at its depth. In one pass compute
\[
 \Delta_R(F)=\big(\Eval(R,F_j)\big)_{j=1}^{s_F},
\]
sharing the computation of all internal matrices. We use the following specialization
of conditional disclosure~\cite[\S4.1]{qww}.

\mhead{One bit}
For a predicate $f$, its digest $P_f$, a public address $x$ and payload bit $\zeta$,
draw independent uniform $s,y\in\Z_q^n$, bounded errors
$e_i\unif\widehat\chi^g$ and uniform $\xi\in[-W,W)$, where
\[
 W=2^{\ceil{\log(2^{2h_0}(gB_eH+B_e+1))}} .
\]
Send $x$, $t'=\bd(y)$, and
\begin{equation}\label{eq:offer}
 c_i=s^\top(P_i-x_iG)+e_i^\top,\qquad
 \beta=s^\top P_ft'+\xi+\zeta q/2 .
\end{equation}
On $f(x)=0$ recover $\zeta$ as $\mathsf{Round}_q(\beta-c_ft')$ since
\begin{equation}\label{eq:ec}
 E_C=W+gB_eH<q/4
\end{equation}
by~\eqref{eq:slack}. On $f(x)=1$ output $\bot$.

\mhead{Packets}
For label pairs $Q=((Q_j^0,Q_j^1))_j$ of length $\kappa$ per label, write
$\Sel(Q,y)=(Q_j^{y_j})_j$. The packet $\Off(R,\Delta_R(F),x,Q)$
offers every bit of $Q_j^0$ under $F_j$ and of $Q_j^1$ under $\neg F_j$.
Negation uses $G-P_{F_j}$ and $-c_{F_j}$. We share $R$ across outputs and
addresses but draw fresh coins per bit, choice and address. Opening with $R,F,x$
delivers $\Sel(Q,F(x))$. The sender reads one digest matrix per offer,
independently of the gate count.

\begin{lemma}[Packet simulation]\label{lem:offers}
For addresses, circuits and label pairs fixed independently of $R$, the packets can
be jointly simulated given $R,F$, the addresses and just their selected labels,
at cost $s_F\kappa\eoff(b)$ per packet, where
\begin{equation}\label{eq:oloss}
 \eoff(b)=2^{-2h_0}+(bg+1)2^{-3h_0}+\elwe .
\end{equation}
A transition uses $bg+1$ samples regardless of $s_F$.
\end{lemma}
\begin{proof}
Send selected bits honestly. For each disabled offer use fresh $t'$ as before
and independent uniform rows and scalar. To justify one replacement, first use
\[
 \beta'=c_ft'+(s^\top y+e')+\xi+\zeta q/2,\qquad e'\unif\widehat\chi .
\]
Since $f(x)=1$ and $Gt'=y$, the shift before adding $\xi$ is at most
$gB_eH+B_e$. Two integer intervals of length $2W$ shifted by $a$ have distance
at most $|a|/(2W)$, also after reduction modulo $q$. Thus this change costs
at most $2^{-2h_0}$.

On a challenge matrix $[M_1\mid\cdots\mid M_b\mid y]$ put $P_i=M_i+x_iG$.
This preserves product uniformity since $x$ was fixed first. Parse the answer
as the rows and the parenthesized scalar above. Compute $c_f$ from the rows.
Equation~\eqref{eq:finite} accounts for the finite errors, and a uniform answer
makes the last scalar uniform even given the rows. All other offers can be generated
honestly or simulated on the received string. The reduction can retain correlated
label pairs and side data sampled before $R$ during these hybrids. Sum over disabled bits.
\end{proof}

\subsection{Garbling for a single evaluation}\label{sec:garble}

We specify the garbling to account for the number of uses of each label.
At depth-zero parameters put $j_g=16n$, $k_g=nL+j_gL/8=3nL$ and
$\kappa=k_g+1$. For a public uniform $U\in\Z_q^{n\times j_g}$ expand a $k_g$-bit
seed by parsing it into a uniform $s$ and the $j_g$ tapes for $\widehat\chi$ and
returning $\bits(s^\top U+e^\top)$. This gives $16nL\ge4\kappa$ bits.
Replacing one hidden stream by uniform given $U$ costs at most
$\egc=\elwe+16n2^{-3h_0}$.

Use a fixed topology of unary and binary gates. Insert copy trees to bound fan-out
by two occurrences and separate output sinks, with linear overhead in the number of
connections. Give wire $i$ an independent matrix $U_i$, a uniform bit $\pi_i$
and labels $W_i^b=(b\oplus\pi_i,\mathrm{seed}_{i,b})$ with independent uniform
seeds. For each outgoing occurrence of a label reserve two disjoint $\kappa$-bit
blocks of its stream, indexed by the other input's visible bit, called its color.
For a gate $o=f(i,j)$ the cell indexed by colors $c=b\oplus\pi_i$ and
$d=b'\oplus\pi_j$ contains
\[
 W_o^{f(b,b')}\ \oplus\ \mathsf{pad}_{i,b,\mathrm{left}}(d)\
                 \oplus\ \mathsf{pad}_{j,b',\mathrm{right}}(c).
\]
Here left and right denote the particular occurrences at this gate, including
when $i=j$. A unary gate uses a single pad per label. Publish all matrices,
tables and output masks. An evaluator with one selected label per input, including
constants, opens one cell at each gate and obtains the output exactly. We call
the labels on this computation active. Direct input labels accompany a garbling.
Other input labels may be supplied by packets.

\begin{lemma}[Joint simulation]\label{lem:gc}
For a circuit of $V$ wires after copying, a garbling and all its active input labels
on one input can be simulated from the public layout and output with gap at most
$V\egc$. The context may use the active labels by randomized postprocessing.
\end{lemma}
\begin{proof}
Replace the inactive stream at each wire by uniform in topological order.
An inactive input seed is absent from the supplied labels. At an internal wire,
every incoming cell containing its inactive label was off the evaluation path.
Such a cell already has a uniform pad from an inactive predecessor, in a slot
used nowhere else. Thus it can be sampled uniformly without knowing the new
challenge seed. Use a stream challenge for that wire, computing the active stream
on the same matrix with an independent seed. This proves the per-wire bound,
provided no other part of the experiment requires inactive labels.

In the final distribution choose active seeds and colors independently at all wires,
make the active cells consistent, and draw the other cells independently uniformly.
Set the output masks by XORing the chosen output colors with the prescribed outputs.
This samples the joint law and supplies in particular all active input labels.
\end{proof}

\section{Balanced \texorpdfstring{$\bal$}{one-third exponent} Witness Encryption}\label{sec:balanced}

\begin{mainthm}[Balanced XWE]\label{thm:we}
Under Assumption~1, every NP verifier $C$ on $m$ witness bits admits perfectly
correct bit witness encryption with encryption time, ciphertext length and
worst-case decryption time at most $\bal\pp(p)$. For all sufficiently large $p$
it has $(2^{p^2},2^{-p^2})$-security on false instances, classically or against
quantum circuits under the respective assumption.
\end{mainthm}

\subsection{Compiling the policy family}

First allow arbitrary positive block lengths and put $J=2^{m_1}$, $I=2^{m_2}$,
$Z=2^{m_3}$. Instantiate~\eqref{eq:policy} using the same verifier at every leaf
and a balanced binary OR tree. With NOT on the two operands followed by NAND,
the depth is at most $d_A=\operatorname{depth}(C)+2m_3+1$.
The layout has $O(Z(1+|C|+m))$ gates. The attribute inputs are the $m_2$ bits
of $v$. The bits of $a$ and the leaf address $z$ are literals.

Choose the ABE parameters at $d_A$. To implement~\eqref{eq:public}, replace
each verifier and OR gate by its matrix computation. Supply $B_i$ at attribute
inputs. Each $a$-literal becomes a bitwise selector between $0$ and $G$ controlled
by the corresponding input of $U_B$. Each $z$-literal has its fixed matrix for
the leaf. Induction on gates gives exactly the matrix in~\eqref{eq:key}
at every $a$. The output width is $s_D=ngL=g^2$ in the ABE parameters.
Lemma~\ref{lem:gates} gives size and generation time $Z\pp(p)$ and depth
$d_C=O((d_A+1)\log^2(g+2))$. Use independent disclosure parameters at this
depth, allowing an output complement. The circuit $\Fin$ is never subjected
to this transformation.

\subsection{Algorithms}

\mhead{Encryption}
On $(1^\lambda,C,\mu)$ perform the following operations.
\begin{enumerate}
\item Generate $(P,R_A)$ as in Section~\ref{sec:abe}. Generate the public string
$R_0$ for $U_B$ and compute $\Delta_{R_0}(U_B)$ once, retaining its output matrices.
\item For each $a$, sample an independent key tape $\rho_a$. Garble $\Fin$
with direct inputs $(P,R_A,\rho_a)$ and a separate input for the bits of $D_a$.
Write $\mathcal G_a$ for the garbling with its direct labels, and $Q_a$ for
the pairs on the digest input. Generate
$L_a=\Off(R_0,\Delta_{R_0}(U_B),a,Q_a)$ with independent packet coins.
\item For each $v$ generate a fresh attribute encryption $c_v$ of $\mu$
as in~\eqref{eq:ae}. Output, in canonical order with public lengths,
\[
 \ct=(1^\lambda,C,P,R_0,(\mathcal G_a,L_a)_a,(c_v)_v).
\]
\end{enumerate}
The setup is internal to encryption. All layouts and tape lengths follow from
the public dimensions. No key or digest value $D_a$ is needed to build a row.

\mhead{Decryption}
Check the format and $C(w)=1$. Reconstruct $U_B$ and open $L_a$ at the supplied
row address. Evaluate $\mathcal G_a$ on the recovered labels and direct labels.
Use the resulting key with $f_a$ and $c_v$ for attribute decryption.

\subsection{Proof of Theorem~\ref{thm:we}}\label{sec:balproof}

The packet returns precisely the labels for $D_a$ by~\eqref{eq:ec}. The garbling
then returns the key for tape $\rho_a$. The supplied $z$ certifies $f_a(v)=0$,
so~\eqref{eq:ea} recovers $\mu$ for every accepting witness and every tape.
For all schedules we can enforce the displayed strict correctness inequalities
by testing their public integer bounds before sampling coins. If a bound fails
in~\eqref{eq:scale}, double $L$ at that layer, retain $n=L^4$ and recompute
dependent parameters in order. Equation~\eqref{eq:slack} makes this adjustment
unnecessary for sufficiently large parameters.

The first step costs $Z\pp(p)$, including the second matrix evaluation.
Each of the $J+I$ records takes $\pp(p)$ time and space. In particular the key
garbling has $V=\pp(p)$ wires, and one packet contains $2s_D\kappa$ bit offers.
Opening can traverse $U_B$ separately for each selected bit. Reconstructing one
policy and evaluating its rows also costs $Z\pp(p)$. Thus length is
$(J+I)\pp(p)$, random-access decryption takes $Z\pp(p)$ time, and both encryption
and sequential decryption take $(J+I+Z)\pp(p)$ time. Append ignored bits to
reach $3\ceil{m/3}$ and take equal blocks.

\mhead{False-instance hybrids}
Fix $C\equiv0$. From real encryption of either bit make two changes.
\begin{enumerate}
\item Simulate the packets by Lemma~\ref{lem:offers}, using the actual selected
digest labels. The inner matrices $B$, the circuit $U_B$, row addresses and
garbling randomness can all be chosen before $R_0$. The reduction knows the
garblings and may evaluate $U_B(a)$ at every address.
\item Simulate each garbling and its active labels by Lemma~\ref{lem:gc}, using
its genuine output $k_{f_a}$. Feed the resulting digest labels into the packet
simulator. No inactive label is needed now. During a switch the reduction can
generate the shared trapdoor and all honest tapes, since the garblings have
independent labels even for equal inputs.
\end{enumerate}
The resulting view is a randomized public function of $P$, the honest key list
and the attribute ciphertexts. For each $v$ and each $a$ we have $f_a(v)=1$.
Apply Lemma~\ref{lem:abe} to change the common bit and undo the two changes.
The total gap is at most
\begin{equation}\label{eq:weloss}
 \eps_{\rm WE}=2J\big(s_D\kappa\eoff(m_1)+V\egc\big)+I\eA(J).
\end{equation}
In particular, the ABE reduction requires neither $R_A$ nor the $\rho_a$.

\mhead{Quantitative accounting}\label{sec:loss}
Count each column, wire, key and scalar statistical charge separately.
The extra work per reduction and the total number of elementary losses are bounded
by $K=2^{O(m)}\pp(p)$, allowing the $JZ$ leaf visits of the reduction.
The samples per challenge are $w_*+1$, $m_1g+1$ or $16n$ in their respective
dimensions, each bounded by a fixed polynomial in that dimension.
With this $K$, and even for $\log K=O(p^2)$, we have eventually
\begin{equation}\label{eq:budget}
 (2^{p^2}+K)^{O(1)}<2^{h_0}\le2^{n^\delta},
 \qquad K(2^{-h_0}+2^{-2h_0})<2^{-p^2}.
\end{equation}
The first inequality includes circuit simulation and the final test. The second
sums the decision gaps and statistical errors. This proves the theorem. We will
reuse the elementary bounds with additional postprocessing charged to $K$.
\hfill$\square$

\section{Balanced \texorpdfstring{$\bal$}{one-third exponent} Null-iO}\label{sec:null}

\begin{mainthm}[Balanced XniO]\label{thm:null}
Under Assumption~1 there is a uniform compiler for Boolean circuits on $m$ inputs
with time and output size at most $\bal\pp(p)$. Every output circuit agrees
with its source on every input. For any two null circuits of equal size and input
length the descriptions have $(2^{p^2},2^{-p^2})$-security for all sufficiently
large $p$, under the corresponding classical or quantum assumption.
\end{mainthm}

We use the WE-to-null strategy of~\cite[\S6.2]{wz}. Two features determine the
parameters. We implement the decoder gate by gate to keep the exponential part of
the size linear. We also arrange that the final comparison need distinguish only
two strings. The second feature lets us enforce simultaneous correctness directly,
whereas \cite[Def.~6.3]{wz} allows negligible correctness error.

\subsection{From a witness to a short encrypted output}\label{sec:decircuit}

At independent depth-zero parameters $(n_0,L_0,q_0,B_{e,0})$ let $k=n_0L_0$ and
choose a uniform seed $z\in\Z_{q_0}^{n_0}$. Form data $X$ from a padded description
of $C$ and $k$ independent balanced encryptions of the successive bits of $z$ under
$C$. Use a universal verifier for the given input length and size. For instance,
a fixed sequence of gates can look up each pair of predecessors by multiplexing
and apply a gate selected by description bits. The description is data, including
where it specifies constants in policy computation. Use the class maxima for depths,
record widths and tapes. All these changes have polynomial cost in $p$ per local
operation.

Construct a public circuit $D(X,w)$ that tests $C(w)$ from the data and returns
$(z,1)$ on success and $(0^k,0)$ otherwise. Indeed, a balanced multiplexer tree
can select one row and one attribute from each ciphertext. For each needed offer
expand the public evaluation on the selected row in parallel across the last-block
leaves. Then evaluate the short garbling and one policy. This gives
$\bal\pp(p)$ size and construction time, and polynomial depth. In particular
the decoder does not replicate a full traversal for each row.

\mhead{Hiding the data}
Use fresh parameters at $d_f=\operatorname{depth}(D)$, denoted by subscript $f$,
and the gadget $G'=G_{n_f+1}$ of width $g'_f=(n_f+1)L_f$. Put $u=g'_f+8h_0$.
Draw independent uniform $v\in\Z_{q_f}^{n_f}$, $U\in\Z_{q_f}^{n_f\times u}$,
bounded $e\unif\widehat\chi_f^u$ and fresh binary $R_i\in\{0,1\}^{u\times g'_f}$
uniformly per data bit. Set
\begin{equation}\label{eq:hideX}
 J_f=\begin{bmatrix}U\\ v^\top U+e^\top\end{bmatrix},
 \qquad Z_i=J_fR_i+X_iG',\qquad \nu^\top=(-v^\top,1).
\end{equation}
Use the public matrix operations of Section~\ref{sec:gates} on $D$ with matrices
$Z_i$ for data and literal matrices $w_iG'$ for the circuit input.
Since $\nu^\top(Z_i-X_iG')=e^\top R_i$, the gate identity bounds the final
error per entry by $uB_{e,f}(g'_f+1)^{d_f}<q_f/4$. This follows from
\eqref{eq:slack}, including the factor $u$. The last column of $G'$ has just
one nonzero entry, $q_f/2$ in the last row. Keeping only that column per output
gives a string $a$ of length $a_0=(k+1)(n_f+1)L_f$. Rounding the inner products
with $\nu$ recovers the $k+1$ outputs exactly. The data can have exponential
length, but $a_0$ is polynomial in $p$.

\subsection{A comparison with a fixed query schedule}

For a length $t$ chosen below, sample $U_0\in\Z_{q_0}^{n_0\times(t-1)}$ uniformly.
Set
\begin{equation}\label{eq:Y}
 Y(z)=\big(\operatorname{msb}(z^\top U_{0,1}),\ldots,
              \operatorname{msb}(z^\top U_{0,t-1}),1\big),\qquad y=Y(z).
\end{equation}
The final bit is a marker. On input $a$, decrypt the columns as above, obtaining
$(z',b)$. The comparison programs compute $bY(z')$ bit by bit. Consequently the
only values reached by the compiled circuit are $0^t$ and $y$. Within the comparison only the target
uses the seed itself. The programs use $v,U_0$.

\begin{lemma}[Stretch]\label{lem:stretch}
Given $U_0$, replacing the first $t-1$ bits of $Y(z)$ for an independent uniform
seed by uniform bits costs at most
\[
 \eps_Y=\varepsilon_{\rm lwe,0}+(t-1)2^{-3h_0}+2^{-n_0}
                      +(t-1)(4B_{e,0}+2)/q_0 .
\]
\end{lemma}
\begin{proof}
Except with probability $2^{-n_0}$, the seed has an odd coordinate. Conditional
on any such seed, each uniform column has a uniform inner product. Adding a bounded
error can change its high bit only within $B_{e,0}$ of either boundary.
Couple with a noisy row, apply~\eqref{eq:finite}, then use~\eqref{eq:lwe}
on $t-1$ columns and take high bits. The marker is untouched.
\end{proof}

\mhead{Programs}
Each output has fan-in-two depth $O(\log(p+2))$ with a constant independent of $t$.
For modular dot products, form all bit partial products, compress triples of words
to two by parallel full adders in logarithmically many rounds, then use a prefix
addition. Carries beyond the modulus length disappear. The two high bits implement
rounding. Two such dot-product stages and the flag test suffice, with at most
one column of $U_0$ per output. The marker output is the flag.

Use width-five permutation branching programs~\cite{bar} starting at state $0$
and ending at $0$ or $1$ according to the output bit. For completeness, represent
false by identity and true by a prescribed five-cycle. With permutations applied
in written order, take $P=(0\,1\,2\,3\,4)$ and $Q=(0\,2\,4\,3\,1)$.
The product $PQP^{-1}Q^{-1}$ has images $(2,4,1,0,3)$, a five-cycle.
Replacing either factor and its inverse by identity gives identity. Conjugation
gives any desired five-cycle for AND. Reversing and inverting a program and
appending its target cycle implements NOT. A literal test is one instruction.
Constant expansion per circuit level gives polynomial length, with a final cycle
sending $0$ to $1$. Implement each instruction by a full round of the $a_0$
positions, inserting identities elsewhere. Use equal branches for constants and
pad with identity rounds. All programs now read the same positions in the same order.

We can therefore fix a common length $d_B\ge1$ from $a_0$ and the per-output depth
bound \emph{before} choosing $t$. Use fresh parameters~\eqref{eq:scale} at
$d=d_B$ and set
\begin{equation}\label{eq:termparam}
 g_5=5nL,\qquad M=2g_5+8h_0,\qquad t=1+nML+8h_0,\qquad W=K=2^{4h_0}.
\end{equation}
The order is $p$, then $k,D$, then $(n_f,L_f,a_0)$, then $d_B$, then
$(n,L,M,t)$, and finally $U_0$ and the actual programs. All these dimensions
are polynomial in $p$.

\subsection{Encoding the comparison}\label{sec:terminal}

Write $\pi^j_{i,b}$ for the permutation of program $j\in[t]$ at instruction
$i\in[d_B]$ on branch $b$. For $a_1\in\{n,5n\}$ use the following matrix pair
whose first matrix has $M$ columns.
\begin{equation}\label{eq:trap}
 B_*=[V\mid G_{a_1}-VR],\qquad T_*=\begin{bmatrix}R\\ I\end{bmatrix},
 \qquad B_*T_*=G_{a_1}.
\end{equation}
Here $V$ is uniform of height $a_1$ and width $M-a_1L$, and $R$ is independent
uniform binary of the required shape. Since $M-a_1L\ge a_1L+8h_0$,
Lemma~\ref{lem:hash} bounds the distance of $B_*$ from uniform by
$\theta(a_1)=a_1L\,2^{-4h_0}/2$.

\mhead{Terminal blocks}
For each $j<t$ sample independent uniform $n\times M$ blocks $A^j_0,A^j_1$.
Draw $(G_0,T_0)$ by~\eqref{eq:trap} with $n$ rows and impose
\begin{equation}\label{eq:two}
 A^t_1=-\sum_{j<t} A^j_{y_j},\qquad
 A^t_0=G_0-\sum_{j<t} A^j_0 .
\end{equation}
Stack $A^j_0,A^j_1$ and three more independent uniform blocks in state order to
obtain $B^j_{d_B+1}$ for every $j$. The marker $y_t=1$ places the two constraints
on different blocks, even when all earlier bits vanish. The sum along $y$ is
zero and the sum along $0^t$ is $G_0$.

\mhead{Transitions}
Generate independent pairs $(B^j_i,T^j_i)$ by~\eqref{eq:trap} with $5n$ rows
for $i\le d_B$. Write $B^j_i[s]$ for state block $s\in\{0,\ldots,4\}$.
For each step and branch sample
$S_{i,b}=I_n+2S^0_{i,b}$ with independent $\widehat\chi$ entries in $S^0_{i,b}$.
Share $S_{i,b}$ across states and programs, independently across $(i,b)$.
Define target blocks
\[
 H^j_{i,b}[s]=S_{i,b}B^j_{i+1}[\pi^j_{i,b}(s)]+F^j_{i,b}[s]
\]
with independent uniform entries of $F$ in $[-W,W)$. For each column $h'$ of
the stack $H^j_{i,b}$ draw $r'$ independently uniformly from $[-K,K)^M$ and
form the corresponding column of the integer matrix $C^j_{i,b}$ as
\begin{equation}\label{eq:edge}
 c=r'+T^j_i\bd(h'-B^j_i r').
\end{equation}
Thus $B^j_i C^j_{i,b}=H^j_{i,b}$ and $\mx{C^j_{i,b}}\le K+g_5$.

\mhead{Published circuit}
Hardwire the encrypted data matrices $Z_i$, the initial blocks $B^j_1[0]$ and
the two transition matrices at every instruction, with the common schedule and
public layout. No permutation, secret, terminal block or clear data is hardwired.
On input $w$ compute $a$ by the public evaluation of Section~\ref{sec:decircuit}.
For each program right-multiply its initial block successively by the matrices
selected by $a$. Add the $t$ results modulo $q$. Accept if the maximum centered
absolute entry is at most $t\eta_B$, where
\[
 \beta_B=\max\{K+g_5,1+2B_e,W\},\qquad \eta_B=d_B(2M\beta_B)^{d_B}.
\]

\subsection{Simultaneous correctness}

Fix any tape and input. Suppress the program index and write $S_i,C_i,F_i$
for the selected secret, edge matrix and error in the visited state block.
Writing $s_i$ for the state after $i$ steps, induction using~\eqref{eq:edge}
gives the product after step $i$ as
\[
 S_1\cdots S_i B_{i+1}[s_i]
 +\sum_{\ell=1}^i S_1\cdots S_{\ell-1}F_\ell C_{\ell+1}\cdots C_i .
\]
Each error term contains $i$ bounded factors and has maximum entry at most
$M^{i-1}\beta_B^i$. The aggregate error over all programs at the end has norm
at most $t\eta_B$. Because the query order is common, the left product $S^*$
is identical in all programs. We have
\begin{equation}\label{eq:parity}
 \log(4Mt\eta_B)=O\big((d_B+1)(h_0+\log(nL+2))\big)=o(L).
\end{equation}
Enforce $4Mt\eta_B<q$ as in Section~\ref{sec:balproof}.
On acceptance by $C$, the terminal sum is zero by~\eqref{eq:two}.
On rejection it is $G_0$. Now $S^*\equiv I_n\bmod 2$, so
$S^*G_0T_0=S^*G_n$ has an entry $q/2$ from an odd diagonal entry of $S^*$.
A binary combination of at most $M$ centered entries representing $q/2$ requires
some entry of magnitude at least $q/(2M)$. Hence
$\mx{S^*G_0}\ge q/(2M)>2t\eta_B$. The triangle inequality on the circle gives
rejection even after adding all errors. The support bounds hold on every input
at once. This uses no injectivity property of the stretch.

\subsection{Hiding null circuits}\label{sec:nullproof}

Fix $C\equiv0$. We give a path from its compiled description to a distribution
depending only on public lengths.

\mhead{Removing the seed and terminal constraints}
First switch the WE messages to zero one bit at a time, keeping the target
computed from the original seed. In each reduction we can choose the seed, all
other encryptions and the enclosing computation. Charge $k$ copies of the
elementary losses in~\eqref{eq:weloss}, reserving room for that computation
in~\eqref{eq:budget}. Now only the target depends on $z$. Use
Lemma~\ref{lem:stretch} to replace its unmarked bits by uniform bits.
The reduction can use the supplied $U_0$ to form all programs.

Discard $T_0$ and make $G_0$ uniform at cost $\theta(n)$.
Then $A^t_0$ is uniform even given the earlier blocks and the hidden target.
For distinct strings $c,c'\in\{0,1\}^{t-1}$, the difference of their sums
$-\sum_{j<t}A^j_{c_j}$ has a fresh uniform block with coefficient $\pm1$.
Collision probability is $q^{-nM}$. The second-moment calculation of
Lemma~\ref{lem:hash} replaces $A^t_1$ by uniform given the earlier blocks at cost
$\tfrac12\sqrt{q^{nM}/2^{t-1}}=2^{-4h_0}/2$. The target is never published.
All terminal stacks are now independent uniform matrices.

\mhead{Removing the programs}
Process $i=d_B,\ldots,1$. At the start of a step the next stacks $B^j_{i+1}$
are independent uniform and all later published edges are independent boxes.
For one branch, permute each stack's blocks by that branch and concatenate all
$5t$ blocks horizontally, obtaining a uniform matrix $V'$ of shape $n\times D_*$
where $D_*=5tM$. Invert these permutations to recover every next stack from
$V'$. The reduction can generate the other branch, the current trapdoors and all
earlier layers. Replace the rows of the branch targets by uniform one common
secret row at a time, across \emph{all} $D_*$ columns. Do this for both branches.

Here is the decision reduction for row $\ell$. Reserve the first $n+8h_0$
challenge columns. By elimination modulo two select $n$ independent ones,
forming $U_*$ with answers $y_*$. A union bound over the $2^n-1$ nonzero
binary left vectors bounds failure by $2^{-8h_0}$. On failure output the same
fixed bit in both games. Otherwise $\det U_*$ is odd, hence invertible modulo
$q$. With remaining columns and answers $U',y'$ form
\[
 V'=U_*^{-1}U',\qquad v'=y_* V'-y',\qquad
 \text{target row}=V'_{\ell,*}+2v'+\xi,\qquad
 \xi\unif[-W,W)^{D_*}.
\]
The matrix $V'$ is uniform conditional on the selection. In the real game
$v'=e_*^\top V'-{e'}^\top$ with independent error-law secret entries because
selection used only matrix bits. After replacing errors by the finite law,
the extra shift $-2{e'}^\top$ costs at most $D_* B_e/W$ by the interval bound.
In the uniform game $v'$ is uniform even given $V',y_*$. Doubling makes it uniform
on the even residues and the independent box supplies fair parity in every coordinate.
Thus the target row is exactly uniform. For $J_0=n+8h_0+D_*$ the per-row loss is
\begin{equation}\label{eq:rowloss}
 \eps_{\rm row}=2^{-8h_0}+J_0\,2^{-3h_0}+D_*B_e/W+\elwe .
\end{equation}

Once both branches have independent uniform targets, condition on $B^j_i,T^j_i$.
The residual $h'-B^j_i r'$ in~\eqref{eq:edge} is uniform independent of $r'$.
With the targets discarded, each column is a uniform box shifted independently
by at most $g_5$ per coordinate. Replace it by the unshifted box at cost
$Mg_5/(2K)$. Now the current trapdoors are unused and the stacks can be made
uniform at cost $\theta(5n)$ each. All earlier edges are common postprocessing.
This restores the induction hypothesis and ultimately makes the initial blocks
uniform. The total cost for these steps is at most
\[
 2nd_B\eps_{\rm row}+2td_BM\,\frac{Mg_5}{2K}+td_B\theta(5n).
\]

\mhead{Removing the encrypted description}
Only~\eqref{eq:hideX} still uses $v$. Replace the bottom row of $J_f$ by uniform
with one $u$-column challenge at cost
$\varepsilon_{\rm lwe,f}+u2^{-3h_0}$. Apply Lemma~\ref{lem:hash} without leakage
to the $(n_f+1)$-row uniform $J_f$. Making every $J_fR_i$ uniform costs at most
$|X|g'_f2^{-4h_0}/2$, even given $J_f$. The shifts $X_iG'$ disappear.
The remaining description has the common layout and a distribution independent
of $C$. Reverse the path for the second null circuit.

All decision widths are polynomial in their respective dimensions, including
$t-1$ at dimension $n_0$ since $t=\pp(p)$ and $p\le n_0$.
All comparison arrays have polynomial size. Only $X$, its encrypted copy and
the expanded decoder require exponential length. Each decoder gate costs
$\pp(p)$ to generate and evaluate homomorphically. Thus compiler time and circuit
size obey Theorem~\ref{thm:null}, and the two paths fit~\eqref{eq:budget}.
\hfill$\square$

\section{Encryption--Decryption Tradeoffs}\label{sec:trade}

\begin{mainthm}[Trading encryption for decryption]\label{thm:trade}
Under Assumption~1 the following uniform schemes have perfect correctness and,
for all sufficiently large $p$, $(2^{p^2},2^{-p^2})$-security on false statements
in the corresponding classical or quantum model.
\begin{enumerate}
\item For every fixed integer $r\ge1$, put $b=\ceil{m/(r+2)}$ and $N=2^b$.
Encryption time and length are $N\pp_r(p)$, and decryption takes
$N^r\pp_r(p)=2^{rm/(r+2)}\pp_r(p)$ time, polynomial in ciphertext length.
\item For $m/\log p\to\infty$, a single encoding algorithm achieves
\[
 T_E,\ |\ct|\le 2^{O(m^{2/3}(\log p)^{1/3})},\qquad
 T_D\le 2^{m-\Omega(m^{2/3}/(\log p)^{1/3})}.
\]
The witness decoder in this regime can take superpolynomial time in the ciphertext
length.
\end{enumerate}
\end{mainthm}

Pad to $r+2$ blocks of $b$ bits. The first two blocks still index rows and
attributes. The remaining $rb$ bits index leaves of~\eqref{eq:policy}.
Even just computing $\Delta_{R_0}(U_B)$ directly would now visit $N^r$ leaves.
We encode the labels needed to use this digest inside a garbling.

\subsection{Trees and local substitution}\label{sec:tree}

A $j$-block tree has $jb$ binary address levels. Its description contains
one leaf circuit, one ordered two-child circuit per height, and a final circuit.
Each module may use shared public data, its address prefix and, where specified,
shared input bits. The leaf uses its full address. Addresses are instantiated
as literals. Apart from shared data and inputs, two subtrees communicate only
through their parent. We count internal gates in the modules separately from
address levels. In $U_B$ a leaf computes the verifier's public matrix,
internal modules implement the OR tree and the final module negates the root.
The input is $a$ and the data include $B,C$.

A \emph{lift} of a circuit $F$ replaces each bit gate by its public matrix
computation and returns the bits of $\Delta_R(F)$ for the new string $R$.
We regard $R$ as constant data in the resulting tree.

\begin{lemma}[Locality]\label{lem:local}
Lifting a tree preserves its address levels and requires one local replacement
per gate or interface bit. Cutting off its top $b$ levels gives a common lower
circuit $H$ with a $b$-bit prefix input whose value at each prefix equals the
corresponding old subtree output.
\end{lemma}
\begin{proof}
Replace a bit wire by the bits of its matrix and each gate by the circuit from
Lemma~\ref{lem:gates}. Reuse this bundle at every occurrence, including when
different outputs use the same gate. Each old connection remains local.
An input uses its assigned matrix. A literal $c$ uses the bits of $cG$.
In particular if $L_i(c)$ is the entire bundle obtained by lifting an address
literal $i$ times, $L_{i+1}(c)$ concatenates the new literal bundles for the
bits of $L_i(c)$. Inductively an address can select between the two fully
expanded bundles. Equivalently retain literal selectors in the template,
since a NAND on two literal matrices returns the literal NAND matrix exactly.

At a cut we expose the prefix as an input of the \emph{already compiled value
circuit}. Its input bits control the existing selections, leaving the suffix
literals and every previously compiled public constant in place. Substitution
of a prefix therefore gives the old value gate by gate. A subsequent lift
assigns fresh matrices to the new prefix inputs. This argument never specializes
a variable's public matrix by substituting a Boolean value for it.
\end{proof}

\subsection{Delivering selected labels for a public tree}

For a public $j$-block tree $T$ with no private inputs and output $y$, define
$\Bind(T,Q)$ to deliver $\Sel(Q,y)$. The pairs $Q$ are secret input values.
The receiver knows the tree description. We require simulation from the selected
labels. This is the only property of $\Bind$ used below.

\mhead{Base case}
When $j=1$, explicitly evaluate all $N$ leaves and the internal and final
modules of $T$. Send $\Sel(Q,y)$ itself. Decoding returns these strings.

\mhead{Recursive encoding}
For $j>1$, cut the top $b$ levels using Lemma~\ref{lem:local} and write
\[
 T=J\big(H(0),\ldots,H(N-1)\big).
\]
Here $J$ includes the final module, and the only input of $H$ is the prefix.
Use fresh independent garblings as follows.
\begin{enumerate}
\item Garble the top circuit
$G:(Q,(x_i)_i)\mapsto\Sel(Q,J(x_0,\ldots,x_{N-1}))$.
Supply active direct labels on $Q$. Retain the label pairs $P_i^{\rm lab}$
on the block $x_i$ intended for $H(i)$.
\item Choose a fresh public address string $R$ for $H$. Let
$h=\bits(\Delta_R(H))$ denote a value to be supplied later.
Garble one packet circuit $E$ that takes $h$ and direct inputs
$R,(P_i^{\rm lab},\omega_i)_i$ and outputs
\[
 \left(\Off(R,\Delta_R(H),i,P_i^{\rm lab};\omega_i)\right)_{0\le i<N}.
\]
The tapes $\omega_i$ are independent and the packet circuit reads its digest
from $h$. Give the direct labels. Retain the pairs $Q'$ on the digest input.
Each digest bit has one input wire, followed by copies as needed.
\item Use Lemma~\ref{lem:local} to describe the $(j-1)$-block tree
$T'$ whose value is $h$. Send $R$, both garblings with their direct labels
and a single recursive object $\Bind(T',Q')$.
\end{enumerate}
Every garbling includes active labels on literal wires. Neither $Q'$ nor the
list of packet tapes occurs in $T'$. The encoder constructs templates at
nonbase levels. The base call evaluates the final transformed tree.

\mhead{Decoding}
Decode the lower object once, evaluate $E$ using the recovered digest labels,
open all $N$ packets at their corresponding addresses, and evaluate $G$ on the
child labels and its direct labels. Induction from the base case and perfect
correctness of the packets give exactly $\Sel(Q,y)$.

\begin{lemma}[Recursive simulation]\label{lem:bind}
Given $T$ and $\Sel(Q,y)$ there is a simulator for $\Bind(T,Q)$ in the presence
of side information jointly sampled with $Q$ independently of this invocation's coins.
If $w$ is the bit width of $H(i)$ and $V_E,V_G$ are the garbling wire counts,
the loss satisfies
\begin{equation}\label{eq:bindloss}
 e_1=0,\qquad e_j\le e_{j-1}+V_E\egc+Nw\kappa\eoff(b)+V_G\egc ,
\end{equation}
with local parameters at each call.
\end{lemma}
\begin{proof}
The base object is the prescribed output. For $j>1$ make the following replacements.
\begin{enumerate}
\item Simulate the lower object on the true active digest labels. Its coins
are independent conditional on the inputs. The reduction can expand $T'$.
\item Simulate $E$ with its active labels from the full vector of packets,
feeding its simulated active digest labels to the lower simulator. Nothing else
uses the fresh pairs $Q'$.
\item Simulate the packets one address at a time from the active child labels.
The child pairs, circuit and addresses were fixed before $R$. Lemma~\ref{lem:offers}
applies even with the top garbling present.
\item Only the active child labels now feed the simulations. Simulate $G$ with
its active labels from $\Sel(Q,y)$. The values $Q$ may also occur in the side
information, which has no access to the fresh inactive labels of $G$.
\end{enumerate}
These changes cost the four summands of~\eqref{eq:bindloss}.
To \emph{sample} the resulting distribution, choose $R$, simulate $G$ from
the prescribed result, simulate packets from its active child labels, simulate
$E$ from those packets, and invoke the lower simulator once on its active
digest labels. Earlier strings may be constants in later trees. Every new string
is fresh, and at the time an earlier packet changes, all dependent lower
encodings have already been simulated. Thus no simulator calls back to a higher level.
\end{proof}

\subsection{Applying the recursion to row keys}\label{sec:outer}

For $r=1$ use Section~\ref{sec:balanced} directly.
For $r>1$ form the $N$ independent key garblings $\mathcal G_a$ as before,
and sample $R_0$ for $U_B$. Garble a single circuit $E_0$ that generates the
$N$ row packets from $\bits(\Delta_{R_0}(U_B))$ and direct inputs
$R_0,(Q_a,\omega_a)_a$. Denote the digest pairs of this garbling by $Q_0$,
its wire count by $V_0$ and its public garbling with direct labels by $\mathcal E_0$.
Let $T_0$ be the $r$-block public tree computing those digest bits.
With all public lengths and the block schedule understood, send
\begin{equation}\label{eq:recursive-ct}
 \big(1^\lambda,C,P,R_0,(\mathcal G_a)_a,\mathcal E_0,
                 \Bind(T_0,Q_0),(c_v)_v\big).
\end{equation}
The outer $R_0$ and each inner string are explicit. Decryption reconstructs
the public templates, decodes $\Bind$, and runs $E_0$ to recover the packets.
It opens just the chosen row and decrypts just the chosen attribute.
Correctness follows from the decoding identity above.

First change $\Bind$ to its simulation, then simulate $E_0$ and its selected
labels from the actual packets. What remains is public processing of the
nonrecursive experiment with $N^r$ leaves. Applying the two row replacements
and the attribute hybrid of Section~\ref{sec:balproof} and reversing gives loss
\begin{equation}\label{eq:rloss}
 2(e_r+V_0\egc)+2N(s_D\kappa\eoff(b)+V\egc)+N\eA(N).
\end{equation}
The private sampler stays in the $N$ short garblings. Only the address enters
a disclosure as an attribute.

\subsection{Uniform bounds for a growing number of blocks}\label{sec:growth}

Consider $1\le r\le p$. There are $r$ public lifts, starting with $U_B$ and
then taking the lower circuit at each cut. Let $d_i$ bound expanded depth before
lift $i$ and let $s_i$ count the bits of the distinct templates, including
interfaces, literal data and schedules. Public upper bounds suffice and can be
computed by adding module depth bounds along a path. Put
\[
 B_i=\log(d_i+2),\qquad S_i=\log(s_i+2),\qquad
 \ell_p=\log(p+2),\quad \ell'_p=\log(2+\ell_p).
\]
Initially $d_0,s_0\le p^{O(1)}$ since $rb=O(m+r)$.
We distinguish the number of copies of a template from its description length.

\begin{lemma}[Cost of the lifts]\label{lem:growth}
For a constant $c_1$ independent of $r$, the templates admit bounds
\begin{align}
 B_{i+1}&\le B_i+c_1\log(2+\ell_p+B_i),\label{eq:brecur}\\
 S_{i+1}&\le S_i+c_1\big(\ell_p+B_i+\log(2+S_i)\big).\label{eq:srecur}
\end{align}
In particular both quantities are $O(U_r)$ for $i\le r$, where
$U_r=(r+1)^2\ell_p$.
\end{lemma}
\begin{proof}
From~\eqref{eq:scale}, $\log(n_i L_i)=5\log L_i=O_\delta(\ell_p+B_i)$.
Lemma~\ref{lem:gates} and the local wiring at a cut give
$d_{i+1}+2\le C(d_i+2)(2+\ell_p+B_i)^2$ for a fixed $C$.
For size, each old gate or interface bit costs at most a fixed polynomial in
$p+d_i+2$ times $\pp(\log(s_i+2))$ for identifiers. This includes the
$b$ input matrices, the rule for each lifted address literal and the public
schedule. The shared matrix computation in Lemma~\ref{lem:local} avoids making
a separate copy of the template for each output. Taking logs gives both recurrences.

First bound $B_i,S_i$ by $C_2(p+i)^2,C_3(p+i)^4$ inductively with sufficiently
large constants. The respective increments under these bounds are logarithmic
and at most quadratic in $p+i$. Since $i\le p$ this gives $B_i=O((i+1)\ell_p)$.
Substitution and summation now yield
\begin{align*}
 B_i&=O\big(\ell_p+i(\ell'_p+\log(i+1))\big),\\
 S_i&=O\big((i+1)\ell_p+(i+1)^2(\ell'_p+\log(i+1))\big).
\end{align*}
Keeping the $\log(i+1)$ term gives the claimed uniform bound.
\end{proof}

\mhead{Widths and honest work}
A cut with output width $w_i\le s_i$ produces $w_i g_i^2$ digest bits
at $g_i=n_iL_i$, which need not equal the next cut width.
The pairs on these bits occupy $2\kappa w_i g_i^2$ bits.
There are $2\kappa w_i$ bit offers per packet. Including inputs, one packet
circuit for all addresses has size at most
\[
 O\big(w_i g_i^2+Nw_i\kappa\pp(p,n_i,L_i)\big)
\]
up to routing and identifier lengths. Copy gates for garbling stay in this
explicit circuit. Neither its tapes nor its copies contribute to the next
lift. The top circuit similarly uses $N$ times a polynomial in the local
template sizes. Lemma~\ref{lem:growth} bounds all such local factors by
$2^{O(U_r)}$.

The encoder adds $N2^{O(U_r)}$ work and length per level, including one base
evaluation. At height $j>1$ the decoder adds $N$ openings on trees of
$N^{j-1}$ leaves with at most $2^{O(U_r)}$ work per leaf, even allowing
separate traversals per bit. The outer decoder opens one row on $N^r$ leaves
and evaluates one policy. Levels add because there is only one recursive call.
Absorbing $r$ in the local factor gives
\begin{equation}\label{eq:cost}
 \log T_E,\ \log|\ct|\le b+O(U_r),\qquad \log T_D\le rb+O(U_r).
\end{equation}
For fixed $r$, $U_r=O_r(\log p)$ and $rb\le rm/(r+2)+r$. There are at least
$N$ attribute records and the header includes $1^\lambda,C$.
Since $m\le(r+2)\log N$, the decoder is polynomial in the actual length.

\mhead{Choosing the number of blocks}
Let $C_*$ bound the two additive overheads in~\eqref{eq:cost} in units of $U_r$.
Fix an integer $c_*$ with $c_*^3>100(C_*+1)$. Take
\[
 r=\max\left\{1,\left\lfloor\frac{1}{c_*}
                \left(\frac{m}{\ceil{\ell_p}}\right)^{1/3}\right\rfloor\right\}.
\]
This rule uses integer roots. When $m/\ell_p\to\infty$ we have
$m/r=\Theta(m^{2/3}\ell_p^{1/3})$, $r=o(m/r)$ and
\[
 \frac{C_*(r+2)(r+1)^2\ell_p}{m}
 \le \frac{C_*}{c_*^3}(1+2/r)(1+1/r)^2<1/8
\]
eventually. Thus the encryption exponent is $O(m/r)$ and
\[
 \log T_D\le m-\frac{2m}{r+2}+r+\frac{m}{8(r+2)}
            =m-\Omega(m^{2/3}\ell_p^{1/3}),
\]
which implies the stated saving. The explicit traversal can visit $N^r$
leaves while $\log|\ct|=o(m)$, explaining the distinction from fixed $r$.
For $m=O(\log p)$ the balanced construction already has polynomial cost.

\mhead{Security}
In~\eqref{eq:bindloss} and~\eqref{eq:rloss} each wire and disabled bit is
charged once per path. The generator takes $16n$ columns, ABE takes $w_*+1$
and each disclosure takes $bg_i+1\le p n_iL_i+1$. These have one common
polynomial bound in their respective dimensions for all levels.
For both choices of $r$, $U_r=O(m+\log p)$ and $(r+2)b=O(m+r)$.
Even expanding every row and all lower subtrees costs at most
$2^{O((r+2)b+U_r)}$ up to polynomial factors in $p$.
The simulator of Lemma~\ref{lem:bind} needs one pass through the levels,
and an enclosing reduction can store its intermediate values. It never
duplicates the test. Thus $K=2^{O(m+\log p)}$ suffices for both work and loss
multiplicity including polynomial circuit overhead. Equation~\eqref{eq:budget}
completes the proof of Theorem~\ref{thm:trade}.
\hfill$\square$

\section{Polynomial-Time LWE and Quasipolynomial Modulus}\label{sec:poly}

Call a family of parameters \emph{polynomially secure} if for every fixed
polynomial sample bound the comparison~\eqref{eq:lwe} has negligible gap in $n$
against every polynomial-size nonuniform test. We retain the classical and quantum
conventions of Section~\ref{sec:pre}. In this section the outer size for security
is $M_{\rm out}=p+2^m$.

\begin{mainthm}[Alternative LWE parameters]\label{thm:weak}
Fix $\eta>0$. The following constructions have perfect correctness and negligible
gap against polynomial-size tests in $M_{\rm out}$.
\begin{enumerate}
\item Assume polynomial security for $n=L^4$ with dyadic $L$.
The three balanced WE costs and the two null-iO costs are at most
$2^{(1/3+\eta)m}\pp_\eta(p)$. For every fixed $r$, the WE exponents
$1/(r+2)$ for encryption and length and $r/(r+2)$ for decoding each increase by
at most $\eta$.
\item Suppose that after normalization,
$\operatorname{depth}(C)\le(m+\ceil{\log p}+2)^a$ for a fixed integer $a\ge1$.
The same balanced WE bound holds assuming polynomial security for
$n=2^h$ and $L=2^{\ceil{\log(h^{a+6})}}$. This is a separate LWE family with
$q=2^{O((\log n)^{a+6})}$.
\end{enumerate}
\end{mainthm}

\subsection{Polynomial security at the large modulus}\label{sec:large}

Set $b_0=4$ and use a size input $P'\ge p$ in place of $p$ in the cryptographic
parameter rules, keeping the original list lengths. First fix the algorithms
and bound their local overhead by $(P')^A$ for a fixed $A$, taking a maximum
over the honest costs under consideration. Indeed, there are only a fixed number
of layers and each dimension is between $P'$ and a fixed polynomial in $P'$.
The same holds for the comparison compiler with its polynomial-length programs.
For a fixed $r$ use the corresponding degree $A_r$.

Only now choose a fixed integer $c>\max(1,A/\eta)$ and take
\[
 P'=p+2^{\ceil{m/c}} .
\]
The balanced costs are bounded for large $p$ by
\[
 \bal(P')^A\le2(p+2)^A\,2^{(1/3+A/c)m}.
\]
Use $A_r$ in the choice of $c$ for the fixed-$r$ costs.
In particular $\eta<1/6$ yields a strict improvement over exponent $1/2$.

We have $P'\le M_{\rm out}\le P'+(P')^c$. Thus even the fully expanded
reductions, their number of transitions and any fixed polynomial test in
$M_{\rm out}$ are polynomial in each local dimension. Statistical errors sum
to a negligible function of $M_{\rm out}$. If the total gap were inverse
polynomial infinitely often, one computational transition at each such length
would have inverse-polynomial gap after division by the polynomial count.
Its dimensions tend to infinity. Pass to a strictly increasing subsequence of
dimensions, hardwire the instance, layer and hybrid index there, and use a
constant test elsewhere. The resulting nonuniform family has fixed polynomial
size and sample bounds and contradicts polynomial security. The constant $c$
must be fixed for this argument.

\subsection{Bounded-depth verifiers}\label{sec:small}

Use the balanced public circuit of Section~\ref{sec:balanced}, with one common
dimension and independent coins at each layer. For an integer $c$ to be chosen,
start with
\begin{equation}\label{eq:small}
 h=\ceil{\log(p+2)}+\ceil{m/c}+16,\qquad n=2^h,\qquad
 h_0=h^2,\qquad L=2^{\ceil{\log(h^{a+6})}} .
\end{equation}
Here $p\le n$, $m=O_c(h)$ and $\log(g+1)=h+O_a(\log h)$.
The policy depth $d_A$ is $O_c(h^a)$ including the disjunction.
The depth $d_C$ of the digest circuit is $O_c(h^{a+2})$ by
Lemma~\ref{lem:gates}. Consequently $\log H_A=O_c(h^{a+1})$ and
$\log H_C=O_c(h^{a+3})$, where the subscripts refer to the respective
depths. The private sampler is outside both computations.

\mhead{An executable cutoff}
We specify the test using integer upper exponents, so there is no need to form
a large noise bound to decide whether the parameters suffice.
Write $\lambda_2(x)=\ceil{\log x}$ for positive integers $x$.
Compute $d_A,d_C$ from the chosen templates, including address selection,
and recompute all widths at the candidate $h$. In the following display $t_0,w_*$
are from Section~\ref{sec:abe}. Form
\begin{align*}
 u_A&=d_A\lambda_2(g+1), & u_C&=d_C\lambda_2(g+1),\\
 u_D&=\lambda_2(t_0^3)+u_A, &
 u_K&=\lambda_2(8h_0t_0(h_0+1))+u_D,\\
 u_W&=2h_0+\lambda_2(gB_e+B_e+1)+u_C .
\end{align*}
Then use
\begin{equation}\label{eq:cutoff}
 \begin{aligned}
 a_A&=1+\max\{\lambda_2(B_e),\lambda_2(t_0w_*B_e)+u_K+u_A\},\\
 a_C&=1+u_W .
 \end{aligned}
\end{equation}
Indeed $D_0,K_0,W$ are at most $2^{u_D},2^{u_K},2^{u_W}$ in their respective
layers. Equations~\eqref{eq:ea} and~\eqref{eq:ec} are bounded by $2^{a_A}$
and $2^{a_C}$, respectively. Accept the candidate precisely when
$\max(a_A,a_C)+2<L$. Otherwise increment $h$ by one and recompute
\emph{all} dependent parameters, depths and bounds. Draw coins only after acceptance.

For example, with $m=c=2^{24}$, $p=2^{99}$ and $a=4$, the initial rule
gives $h=117$, $L=2^{69}$. The allowed depth $(m+101)^4$ already gives
$\log H_A>186(m+101)^4>L$. Thus the initial sufficient bound can fail.
The loop stays on the assumed family. For fixed $a,c$ the exponents in
\eqref{eq:cutoff} are $O_c(h^{a+1}+h)$ and $O_c(h^{a+3}+h^2)$
respectively, since $\log t_0,\log w_*=h+O_a(\log h)$.
They are eventually below $L-2$. The loop terminates and changes only
bounded outer sizes.

\mhead{Cost and security}
The finite table error is $O(2^{2h-L/8})$ plus the Gaussian tail, below
$2^{-3h^2}$ eventually. The sampler, hashing and interval losses are
$2^{-\Omega(h^2)}$ after polynomial local factors. Even $2^{O(m)}\pp(n)=2^{O_c(h)}$
uses preserve negligibility. All local bit lengths, tape lengths and column counts
are polynomial in $n$. In particular $L$ is divisible by eight, and the sampler
uses only the bit length of $H_A$ in its complexity. The subsequence argument
of Section~\ref{sec:large} applies since $n$ and $M_{\rm out}$ are polynomially
related for fixed $c$.

Before choosing $c$, bound local overhead by $n^{A_a}$ using $p\le n$
and the fixed functions of $n$ in~\eqref{eq:small}. The degree $A_a$ is
independent of $c$. Eventually $n<2^{18}(p+2)2^{m/c}$, so any fixed
$c>\max(1,A_a/\eta)$ gives the claimed exponent. This proves
Theorem~\ref{thm:weak}. Each additional fixed public lift introduces at most
two more powers of $h$ in the depth bound. Increasing the power in $L$
accordingly and testing every disclosure layer extends the argument to fixed $r$.
The polynomial-length comparison programs of Section~\ref{sec:null} are outside
this bounded-depth calculation.
\hfill$\square$

\subsection{Quasipolynomial security and sublinear overhead}\label{sec:quasi}

Suppose instead that~\eqref{eq:lwe} has gap at most $2^{-(\log n)^{1+\rho}}$
against size $2^{(\log n)^{1+\rho}}$ for a fixed $\rho>0$ and every fixed
polynomial sample bound. Fix a rational
$\max\{1/(1+\rho),1/2\}<\alpha<1$. Use $\ceil{m^\alpha}$ in place of
$\ceil{m/c}$ in either dimension rule. For the large modulus retain $b_0=4$.
For bounded depth use the assumption with power $a'+6$ in $L$, where
$a'=\ceil{a/\alpha}+1$, since $d_A=O(h^{a/\alpha})$. Retain the cutoff
test and the extra powers for additional fixed lifts.

In both cases $\log n=\Omega(\log p+m^\alpha)$, so
$(\log n)^{1+\rho}=\omega(m+\log p)$. Even $h^2$ in the smaller-modulus
schedule dominates $m+\log p$. Thus all fixed-layer reductions fit, with
negligible gap against polynomial tests in $M_{\rm out}$. Charging the new
dimensions gives balanced costs $2^{m/3+O(m^\alpha)}\pp(p)$ in the respective
settings, and the same additive $O(m^\alpha)$ in the fixed-$r$ exponents.
For the large modulus one may also use $P'=p+2^{\ceil{m^\alpha}}$ in
Section~\ref{sec:growth}, choosing $r$ with $\log(P'+2)$ in place of $\ell_p$.
When $m/\log p\to\infty$ this logarithm is $o(m)$, so the encoding exponent
$O(m^{2/3}(\log(P'+2))^{1/3})$ is sublinear. The one-pass accounting there
gives work and multiplicity $2^{O(m+\log P')}$, as required for this security
scale. The slow-decoder qualification still applies.

\section{Open Problems}\label{sec:open}

An encoder writing two explicit lists on $m_1,m_2$ address bits spends at least
$2^{\max(m_1,m_2)}$ steps. A decoder visiting every leaf on the remaining
$m_3$ bits spends at least $2^{m_3}$ steps. Thus this architecture satisfies
$2\log T_E+\log T_D\ge m$ up to additive constants. Can one avoid a full traversal
or dispense with one list to obtain \emph{both} times $2^{\eps m}\pp(p)$ for
every fixed $\eps>0$ from LWE? The ultimate question is whether LWE suffices for
polynomial-time witness encryption for NP.

\end{document}